\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{284F80}
\definecolor{accent}{HTML}{8E421D}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EEF3F9}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Arithmetic Theory of Structural Realizability: Which Fields Detect a Missing Point?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v1.145},
pdfkeywords={rational points, arithmetic spectra, Galois actions, matroid realizability, recovery depth},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/realizability.html}
\newcommand{\ed}{https://liyc-math.github.io/realizability/r000001-47e3ebba2fbb}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Arithmetic Theory of Structural Realizability: Which Fields Detect a Missing Point?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Title and abstract}{start}\hypertarget{sec-start}{}\label{p-start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Arithmetic Theory of\\Structural Realizability\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}Which Fields Detect a Missing Point?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
Two systems of equations can agree over every finite field and have solutions over number fields of exactly the same degrees, yet disagree over a specified quadratic field. This survey asks how much arithmetic information is needed to recover the fields of realization. Among rank-three matroids on at most $n$ labels realizable in characteristic zero, the least Galois field controlling realization at good primes can have degree doubly exponential in $n$. For a general system, suppose a second system loses some positive answers and adds none. How many algebraically independent parameters must a test field have to expose a loss? The least dimension of a presentation bounds this recovery depth from above. We explain both formulas and the open question of equality over number fields, focusing on open subsets of K3 surfaces.
\end{abstract}

\sub{Two tests with the same list of degrees}
Write $T_{a,b}$ for the equation
\[
                (x^2-a)(x^2-b)(x^2-ab)=0 .
\]
In a finite field of odd order the product of two nonsquares is a square. Zero is a square, and in characteristic two every element of a finite field is a square. This settles the finite-field test.

\begin{center}
\begingroup\smalltab\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}lcccc@{}}
\toprule
&\textbf{All finite fields}&\textbf{Number field degrees}&$\mathbb Q(\sqrt3)$&$\mathbb Q(\sqrt5)$\\\midrule
$T_{2,3}$ & Yes & All even degrees &\textcolor{blue}{\textbf{Yes}} & No\\
$T_{2,5}$ & Yes & All even degrees &No &\textcolor{blue}{\textbf{Yes}}\\
\bottomrule
\end{tabular}\par\endgroup
\end{center}

Over a number field, a root generates a quadratic subfield over $\mathbb Q$. Both systems have a root in $\mathbb Q(\sqrt2)$. Extensions of this field realize every positive even degree over $\mathbb Q$.

\key{The degree test asks if \emph{some} number field of a given degree works. The last two columns specify the field. Which of these finer tests do we really need?}

{\smalltype\color{slate}\textbf{Keywords}\enspace Rational points, arithmetic spectra, Galois actions, matroid realizability, recovery depth.\par
\textbf{2020 Mathematics Subject Classification}\enspace Primary 14G05. Secondary 14G15, 12F10, 03C60.\par}

\foot{\textbf{Research survey}\enspace Based on Yangcheng Li's \href{\site}{web edition w001}, text 1.145 \cite{Book}. See the \pg{map}{reading paths} and \pg{atlas}{source guide}.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What does a field test remember?}{01\quad RESEARCH PROGRAM}
A list of triples prescribes which three columns of a matrix should be independent. Can we choose coordinates over the field at hand so that precisely those triples are independent? For a matrix with three rows, this is a system of determinant equations and inequations. Adding a free coordinate to a nonempty realization space changes the dimension without changing a single answer.

\sub{The object of comparison}
Fix a base field $k$. A finite-type $k$-scheme $X$ gives a point predicate on extensions $F/k$,
\[
                    P_X(F)=\one\{X(F)\ne\varnothing\}.
\]
Two presentations give the same predicate if they agree on every extension. Write $Q\le P$ if every positive answer for $Q$ is positive for $P$. A product requires both factors to have points, while a disjoint union allows either. We write these operations as $\wedge$ and $\vee$.

For $Q\le P$, a loss is a field where $P$ holds and $Q$ fails. The \emph{recovery depth} of $P$ is the smallest bound on transcendence degree sufficient to expose every possible loss. Does it equal the least dimension of a presentation? Both are one for the conic on \atp{conic}. For the surface on \atp{surface}, the dimension is two and the depth is either one or two.

\sub{Reading paths}
\begingroup\smalltab\renewcommand{\arraystretch}{1.43}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Where it leads}\\\midrule
\pg{plane}{Which fields work?}&Quadratic fields and a conic, pp.~\pg{plane}{3}--\pg{conic}{4}&Prime powers and large control fields, pp.~\pg{period}{5}--\pg{cost}{8}\\
\pg{depth}{How deep must we test?}&Minimal positive types, pp.~\pg{depth}{9}--\pg{recover}{11}&One exceptional field and many depths, pp.~\pg{fivefold}{12}--\pg{levels}{13}\\
\pg{logic}{What can we recognize?}&An implication over all extensions, pp.~\pg{logic}{14}--\pg{decision}{15}&Embeddings of small subfields, pp.~\pg{recognition}{16}--\pg{galois}{17}\\
\pg{surface}{Why is depth two hard?}&An open K3 surface, pp.~\pg{surface}{18}--\pg{tower}{19}&Counting curves and their reductions, pp.~\pg{images}{20}--\pg{frontier}{22}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{A change of base}
Over $\mathbb Z$ we fix equations before reducing modulo primes. Each finite field tests a fibre in positive characteristic. The choice of integral model matters at exceptional primes. Away from them, a uniform form of the Lang--Weil estimate \cite{LW} leads to a single Galois action for all extension degrees.

\foot{\textbf{Scope}\enspace Theorem numbers and problem status refer to \cite{Book}. The argument with planes on \atp{plane} and the three tests on \atp{frontier} develop the opening example of this survey.}

\head{plane}{Seven predicates with the same spectrum}{02\quad QUADRATIC TESTS}
Take distinct primes $p_1,\ldots,p_r$, $r\ge3$. A vector $u\in\mathbb F_2^r$ specifies the square class of $a_u=\prod_i p_i^{u_i}$, where each exponent is zero or one. The classes are distinct by the parities of the prime valuations. For a subspace $U$ let $T_U$ be the disjoint union of the equations $x^2=a_u$ for $0\ne u\in U$.

\key{\textbf{Quadratic test.} Write $P_U=P_{T_U}$ over $\mathbb Q$. For all $U,V$,
\[
       P_U\le P_V\quad\Longleftrightarrow\quad U\subseteq V .
\]
Every plane has the same finite-field answers and the same set of number field degrees as the examples on the first page.}

\textbf{Proof.} Inclusion $U\subseteq V$ gives $P_U\le P_V$ because every equation on the first list occurs on the second. Conversely, for $0\ne u\in U$ test at $E_u=\mathbb Q(\sqrt{a_u})$. A root of $x^2=a_v$ there, for $v\ne0$, forces $E_v=E_u$ by degree. Two nonsquare rational numbers generate the same quadratic extension by adjoining their square roots exactly when their ratio is a square. Thus $v=u$.

For a plane with basis $u,v$, the third nonzero vector is $u+v$. In odd characteristic away from the primes dividing $a_u a_v$, its class is the product of the first two. At a prime dividing $a_u a_v$ at least one equation has the root zero. The argument on the first page now applies, including the degree calculation. For every $m\ge1$ an Eisenstein polynomial at a finite place of $E_u$ gives an extension of relative degree $m$. \hfill$\square$

\sub{How large is the ambiguity?}
Choose two independent ordered vectors and divide by the number of ordered bases per plane. We obtain
\[
                   \frac{(2^r-1)(2^r-2)}{6}
\]
pairwise incomparable predicates with identical spectra. At $r=3$ there are seven. Taking $p_1,p_2,p_3=2,3,5$ gives the two coordinate planes used above.

Every positive field contains a copy of one of the $E_u$ with $0\ne u\in U$. Consequently any $Q\le P_U$ that is positive at these finitely many quadratic fields already equals $P_U$.

\foot{\textbf{Two tasks}\enspace Testing a known predicate for a loss differs from identifying an unknown plane. The latter problem has an exact three-test solution for $r=3$ on \atp{frontier}.}

\head{conic}{Can all algebraic fields miss a difference?}{03\quad A GENERIC POINT}
Consider the projective conic $C$ over $\mathbb Q$ given by $x^2+y^2+z^2=0$. A real embedding excludes a point. There is a point over $\mathbb Q(\ii)$, where $\ii^2=-1$. Over a finite field of odd order $q$ the two sets of values $x^2$ and $-1-y^2$ each have size $(q+1)/2$ and so intersect. In characteristic two use $[1:1:0]$.

\sub{A test field with no new algebraic constants}
Put $F=\mathbb Q(C)$. The generic point gives $P_C(F)=1$. Geometric integrality implies that every element of $F$ algebraic over $\mathbb Q$ is rational. A zero-dimensional finite-type scheme with an $F$-point would therefore already have a rational point. No such scheme can present $P_C$.

Can we keep all the algebraic answers of $C$ while removing this one generic answer? The following existence result does the work. For a number field $k$ and finitely many finitely generated regular extensions $F_j/k$, \bk{483}{Theorem 171.2} constructs one smooth projective scheme $V$, possibly disconnected, with no points over $k$ or any $F_j$, but with a point over every proper algebraic extension of $k$.

\sub{Apply the result with one forbidden field}
Take $k=\mathbb Q$ and $F_1=F$. The product $C\times V$ loses the point over $F$. Over $\mathbb Q$ both original and product tests fail. At every other algebraic extension the extra factor has a point.
\begin{center}
\begingroup\smalltab\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}lccc@{}}\toprule
&$\mathbb Q$&\textbf{Proper algebraic }$E/\mathbb Q$&$\mathbb Q(C)$\\\midrule
$P_C$&0&$P_C(E)$&1\\
$P_{C\times V}$&0&$P_C(E)$&0\\\bottomrule
\end{tabular}\par\endgroup
\end{center}

\key{One parameter suffices to detect any loss from $P_C$. A point has an image on $C$ whose residue field has transcendence degree at most one. A competitor true over that field stays true after extension. The product proves sharpness.}

\foot{\textbf{The arithmetic input}\enspace \bk{483}{Theorem 171.2} avoids a prescribed finite list of regular fields. The fivefold of \atp{fivefold} gives a different construction with additional geometric properties.}

\head{period}{Which extension degrees are possible?}{04\quad ONE FINITE FIELD TOWER}
Fix a prime $p$ and let $S$ be the set of positive integers $m$ for which an $\mathbb F_p$-scheme $X$ of finite type has a point over $\mathbb F_{p^m}$. An embedding of finite fields takes a point to a point. Thus every multiple of a member also belongs to $S$.

\key{\textbf{\bk{21}{Theorem 2.2}.} Exactly the sets closed under taking multiples and eventually periodic occur. Each is obtained by deleting finitely many terms from
\[
                    T=\bigcup_{d\in D}d\mathbb Z_{>0}
\]
while retaining closure under multiples. The finite set $D$ is unique if no two distinct members divide one another. Its least common multiple is the least eventual period, with value one when $D$ is empty.}

\sub{Why only finitely many gaps?}
Partition the geometric points into disjoint geometrically irreducible locally closed strata permuted by Frobenius. A point fixed by the $m$th power lies in a stratum fixed by that power. Thus the orbit length of its stratum divides $m$. Conversely each stratum acquires points at all sufficiently large multiples of its orbit length by Lang--Weil \cite{LW}, or immediately in dimension zero.

For the inverse construction take one affine line over each $\mathbb F_{p^d}$, viewed over $\mathbb F_p$. The degrees of closed points on the disjoint union run through $T$. Delete the finitely many closed points of the forbidden degrees. Closure under multiples ensures that no smaller surviving point restores a missing answer.

\sub{A period with both generators missing}
Take $D=\{2,3\}$. On the first line impose $x^{p^4}\ne x$ and on the second $x^{p^3}\ne x$. A point on the first requires even $m$ with $m\nmid4$. On the second it requires $3\mid m$ with $m\nmid3$.

\begin{center}
\begin{tikzpicture}[x=.86cm,y=1cm]
\foreach \m in {1,...,16}{\node[font=\small] at (\m,0) {$\m$};}
\foreach \m in {6,8,9,10,12,14,15,16}{\fill[blue] (\m,.43) circle (3pt);}
\foreach \m in {2,3,4}{\draw[accent,line width=1pt] (\m,.43) circle (3pt);}
\end{tikzpicture}\par
{\smalltype\color{slate}Solid dots mark the spectrum. Open circles mark deletions. The least eventual period is six.}
\end{center}

\foot{\textbf{Volume I}\enspace \bk{21}{Theorem 2.2} and \bk{22}{Corollary 2.3}. A zero-dimensional model exists for a nonempty spectrum exactly when no deletions are needed in its canonical description.}

\head{control}{How much of Frobenius do we need?}{05\quad VARYING THE PRIME}
Let $X$ be a finite-type scheme over $\mathbb Z$. For each prime we could find a separate period and gap list. \bk{22}{Theorem 3.1} gives a single description across primes. There is a finite Galois extension $L/\mathbb Q$ with group $G$ acting on a finite set $\Omega$ such that, outside one finite set of primes, for \emph{every} $m\ge1$,
\[
 X(\mathbb F_{p^m})\ne\varnothing
 \quad\Longleftrightarrow\quad
 \operatorname{Frob}_p^m\in B,\qquad B=\{g\in G:\Omega^g\ne\varnothing\}.
\]
Stratify first in characteristic zero. After discarding finitely many primes the strata reduce with the required dimensions and geometric irreducibility. Uniform bounds on degree and dimension allow one point-count threshold to work for all remaining prime powers.

\sub{The smallest field carrying the answer}
Changing the strata can change the action. Let $N=\{g\in G:Bg=B\}$. This is a normal subgroup since $B$ is conjugation invariant. Passing to $G/N$ keeps precisely the information needed to decide membership in $B$.

\key{\textbf{\bk{23}{Theorem 3.4}.} The field $K_X=L^N$ is the smallest Galois extension through which the good-prime test factors. If two prime-field tests disagree only on a set of primes of density zero, then away from a single finite set they agree at every extension degree.}

Indeed, compare both supports in the group of a common Galois extension. By Chebotarev the disagreement density is the proportion of elements in their symmetric difference. Hence the supports coincide, and we can take all powers. Every kernel through which the test factors stabilizes the support, which proves minimality.

\sub{Two small actions}
For $T_{2,3}$ every element of the biquadratic group fixes a root, so $K_X=\mathbb Q$. For $x^3=2$ the group $S_3$ acts on three roots. The identity and three transpositions fix a root. The two remaining elements are 3-cycles. No nontrivial right translation preserves this pair, so the full splitting field is required. The density is $2/3$ for $3\nmid m$ and one otherwise.

\foot{\textbf{Volume I}\enspace \bk{22}{Theorem 3.1}, \bk{23}{Theorem 3.4} and \bk{24}{Remark 3.6}. Merely knowing equal densities is weaker. Two different quadratic fields have the same splitting density but different splitting primes.}

\head{density}{What can density tell us about the first field?}{06\quad A SHARP GAP}
Suppose $X$ has a nonempty generic fibre. Write $h$ for the least degree of a number field carrying a point of $X$ and $\delta$ for the natural density of the primes with $X(\mathbb F_p)\ne\varnothing$. Regard number fields as subfields of a fixed algebraic closure. Distinct conjugate copies count separately.

\key{\textbf{\bk{25}{Theorem 4.1}.} Always $h\delta\ge1$. If $E_1,E_2$ are distinct fields of minimum degree and $r=[E_1E_2:E_1]$, then
\[
                   h\delta\ \ge\ 2-\frac1r\ \ge\ \frac32 .
\]
Below $3/2$ there is a unique field of minimum degree and it is Galois.}

\sub{Where the gap comes from}
Choose a finite Galois extension containing both the control field and the fields being compared. In its group $G$ a field $E$ carrying a point contributes the entire subgroup $H_E$ fixing $E$ pointwise to the support $B$. Indeed a Frobenius element in this subgroup gives a place of residue degree one in $E$. Outside finitely many primes we can reduce the point at that place. Chebotarev supplies primes for every such conjugacy class.

If $[E:\mathbb Q]=h$, then $|H_E|/|G|=1/h$. For two such fields the intersection fixes the compositum. Inclusion and exclusion give
\[
      \delta=\frac{|B|}{|G|}\ge
      \frac{|H_{E_1}\cup H_{E_2}|}{|G|}=\frac2h-\frac1{hr}.
\]
When $h\delta<3/2$, all conjugates of a field of degree $h$ carrying a point must therefore equal that field. This proves normality.

\sub{The endpoint occurs for a quartic}
For $X$ given by $x^4=2$, let $\alpha$ be the positive real root. Eisenstein's criterion gives $h=4$. The fields $\mathbb Q(\alpha)$ and $\mathbb Q(\ii\alpha)$ are distinct. Their compositum has degree eight, obtained by adjoining $\ii$ to the real field. The Galois group acts as the eight symmetries of the square of roots. Only the identity and the two reflections through opposite vertices fix a root. Thus $\delta=3/8$, giving $h\delta=3/2$.

\foot{\textbf{Equality at the lower endpoint}\enspace By \bk{25}{Theorem 4.1}, $h\delta=1$ precisely when a Galois field of degree $h$ carries a point and the support is its complete splitting condition. The \bk{26}{quartic example} attains the two-field bound.}

\head{cost}{How large can the control field be?}{07\quad RANK-THREE MATROIDS}
A rank-three matroid prescribes which triples in a labelled list of columns are bases. A realization over $F$ is a matrix with three rows whose nonzero maximal minors occur exactly on those triples. The equations and inequations have degree three. The number of labels measures the size of the configuration.

\sub{Five extremal questions}
For inputs on at most $n$ labels require realizability over the relevant algebraic closure. For each fixed prime $p$, \bk{11}{Theorem 1.1} gives the following growth rates as $n$ tends to infinity.

\begingroup\smalltab\renewcommand{\arraystretch}{1.45}
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
\textbf{Quantity}&\textbf{Extremum}&\textbf{Order}\\\midrule
$H_3$&Largest minimum number field degree&$\log H_3=\Theta(n)$\\
$U_{3,p}$&Largest minimum extension degree over $\mathbb F_p$&$\log U_{3,p}=\Theta_p(n)$\\
$D_3$&Smallest positive prime-field density&$-\log D_3=\Theta(n)$\\
$B_3$&Largest degree of a Galois field whose completely split primes give a realization spectrum up to finite error&$\log B_3=\Theta(n)$\\
$A_3$&Largest degree of the least control field&$\log\log A_3=\Theta(n)$\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Why the extra logarithm?}
A point in one small extension suffices for the first problem. For control we must decide whether each group element fixes \emph{some} point of a permutation set. A list of $s$ letters permits a group of order $s!$. The kernel of the action preserves the answer, so this is also an upper bound for the least control degree.

The geometric part of the proof bounds a sufficient list by $\exp(O(n))$. Simply counting the original components would miss intersections. Two components exchanged by Frobenius can meet at a fixed point. A bound on the total degree of the relevant supports accounts for these contributions.

\key{Large symmetric groups in the lower constructions show that the extra logarithm is necessary. The double exponential persists even if we require a projective frame and only finitely many realizations over $\overline{\mathbb Q}$ after frame normalization.}

\foot{\textbf{Volumes I and III}\enspace See \bk{12}{the proof plan}, \bk{199}{Theorem 44.1} and \bk{200}{the factorial bound}. The reverse problem of prescribing both spectra is discussed on \atp{atlas}.}

\head{depth}{When are two fields the same test?}{08\quad POINT TYPES}
Fix a field $k$. Let $\mathcal L_k$ consist of the point predicates of finite-type $k$-schemes, identifying predicates with identical answers on all extensions of $k$. An extension $F/k$ determines its \emph{point type}
\[
 e_F=(P(F))_{P\in\mathcal L_k},\qquad
 \Omega_k=\{e_F:F/k\},\qquad [P]=\{e_F:P(F)=1\}.
\]
Order types by inclusion of their positive answers. An embedding $F\hookrightarrow E$ over $k$ gives $e_F\le e_E$. More generally, $e_F\le e_E$ holds exactly when each finite list of equations and inequations over $k$ solvable in $F$ is solvable in $E$. The witnesses for different lists may be incompatible.

\sub{A field can lose a parameter}
If $k$ is infinite, then $e_{k(t)}=e_k$. Indeed, in an affine chart a $k(t)$-point has finitely many rational functions as coordinates. Specialize $t$ at a value in $k$ avoiding all their poles. For any required nonvanishing, also avoid the finitely many zeros of the corresponding nonzero function. This gives a $k$-point. Yet there is no $k$-embedding of $k(t)$ into $k$.

\sub{Which sets of answers are geometric?}
A basic neighborhood fixes finitely many answers of either sign. It has the form $[R]\setminus[S]$, using products for positive requirements and disjoint unions for excluded ones. First-order compactness makes $\Omega_k$ compact. Indeed, finite satisfiability of a pattern gives a field realizing the whole pattern, with constants naming $k$.

\key{The sets $[P]$ are precisely the upward closed sets that are both open and closed. Consequently, if every finite part of a type occurs among a family of observations, every predicate true throughout that family is true at the type itself.}

To see why every such set comes from a predicate, let $U$ be a clopen upward set and fix $e\in U$. Each $f$ outside $U$ lacks some positive answer of $e$. Compactness of the complement gives a finite conjunction true at $e$ and false outside $U$. Compactness of $U$ now combines finitely many such conjunctions by disjunction.

\foot{\textbf{Volume II}\enspace \bk{353}{Theorem 112.1}. The order corresponds to embedding in an ultrapower of the larger test field. The topology uses finite lists of answers, even when $k$ is uncountable.}

\head{dimension}{How small can a presentation be?}{09\quad MINIMAL POSITIVE TYPES}
Let $P$ hold over at least one extension, written $P\ne0$. Call a type positive if it belongs to $[P]$. Write $M(P)$ for the minimal elements of $[P]$. Every positive type dominates one of them. Below any chosen positive type, compactness gives a lower bound for each chain of positive types by intersecting their closed lower sections. Apply Zorn's lemma in the reverse order.

For $m\in M(P)$ define its \emph{rank} $\lambda(m)$ as the least transcendence degree of a finitely generated representative. Given $P=P_X$ and $e_E=m$, an $E$-point of $X$ has image $x$ with residue field $\kappa(x)\subseteq E$. This field is finitely generated and positive. Minimality gives $e_{\kappa(x)}=m$ and hence $\lambda(m)\le\dim X$.

\key{Let $d_{\rm all}(P)$ be the least dimension of a finite-type presentation and $q(P)$ the least number of top-dimensional irreducible components at that dimension. Then
\[
 d_{\rm all}(P)=\max_{m\in M(P)}\lambda(m),\qquad
 q(P)=\#\{m\in M(P):\lambda(m)=d_{\rm all}(P)\}.
\]}

\sub{Why the lower bound can be attained}
For each minimal type $m$, choose a representative of least transcendence degree and a point over it. Its image has residue field of type $m$. That field has transcendence degree at most $\lambda(m)$ by inclusion, and at least $\lambda(m)$ by definition. The closure of the image therefore has dimension exactly $\lambda(m)$.

The resulting predicates cover every type above a minimal type. Compactness gives a finite subcover of $[P]$. The disjoint union of the selected closures realizes $P$. In any optimal presentation, a type of maximal rank must occur at a generic point of a top-dimensional component. Distinct such types require distinct components.

\sub{Two minimal types of different ranks}
Over $\mathbb Q$ take the disjoint union of the projective conic $C\subset\mathbb P^2$ given by $x^2+y^2+z^2=0$ and $\operatorname{Spec} L$ for $L=\mathbb Q(\sqrt2)$. The conic has no $L$-point by a real embedding. Its function field contains no copy of $L$ since its constants are $\mathbb Q$. The two generic types are incomparable. We check their minimality on the next page.

\foot{\textbf{Volume II}\enspace See \bk{365}{Theorem 113.1}, \bk{366}{the rank and multiplicity formulas} and \bk{367}{the finite subcover}. We finish the calculation for this union on \atp{recover}.}

\head{recover}{How many parameters detect a lost answer?}{10\quad RECOVERY FROM BELOW}
For $P\ne0$ let $\gamma(P)$ be the least integer $t\ge0$ such that every finite-type $Q\le P$ agreeing with $P$ through transcendence degree $t$ equals $P$. Let $A_t(P)$ consist of the types of finitely generated positive fields in that range. Residue fields suffice to detect any loss, so agreement means $A_t(P)\subseteq[Q]$.

\key{\textbf{\bk{370}{Theorem 113.8}.} Over any field $k$,
\[
 \gamma(P)=\min\{t\ge0:M(P)\subseteq\overline{A_t(P)}\}\le d_{\rm all}(P).
\]
The bar denotes topological closure. At a minimal type, each finite pattern of answers may come from a different field. A representative used to compute $\lambda$ must supply all patterns at once.}

\textbf{Proof.} If $[Q]$ contains $A_t(P)$, it contains its closure and every type above that closure. This proves sufficiency. Conversely, let a minimal type $m$ lie outside the closure. Every type in the closure is positive and distinct from $m$, hence cannot lie below $m$. Choose for each such type a predicate true there and false at $m$. A finite subcover gives a disjunction $R$ of these predicates. Then $P\wedge R$ agrees throughout the required range but fails at $m$. \hfill$\square$

\sub{A test that survives adding a second component}
Return to $P=P_C\vee P_{\operatorname{Spec}L}$ on \atp{dimension}. Over any extension of $\mathbb Q$ with a conic point, $C$ becomes rational and every nonempty open has a point. A solution over $\mathbb Q(C)$ specializes on such an open by avoiding the poles of its coordinates. Thus the generic conic type lies below every positive conic type. A finite extension representing this type would embed in $\mathbb Q(C)$, hence equal $\mathbb Q$, where the conic has no point. Its rank is therefore one. The type of $L$ has rank zero and lies below every type admitting a copy of $L$. The two minimal types give $d_{\rm all}=q=1$.

By \bk{483}{Theorem 171.2} a projective scheme $V$ has points over every proper algebraic extension of $\mathbb Q$ but none over $\mathbb Q(C)$. The competitor $P\wedge P_V$ agrees at every algebraic extension, including $\mathbb Q$, and fails at $\mathbb Q(C)$. Thus $\gamma=1$ as well.

\foot{\textbf{Volume II}\enspace \bk{370}{Theorem 113.8}, \bk{372}{Example 113.9} and \bk{484}{Theorem 171.3}. Over number fields, whether $\gamma=d_{\rm all}$ always holds remains open in this edition.}

\head{fivefold}{One exception among algebraic extensions}{11\quad A BRAUER--MANIN OBSTRUCTION}
Let $k$ be a number field and $\mathfrak p$ any finite place of $k$. \bk{690}{Theorem 407.1} constructs a smooth projective geometrically unirational fivefold $Z_{\mathfrak p}$ with a point over every completion of $k$, no $k$-point, and Zariski dense points over every proper algebraic extension of $k$.

\sub{Why two classes suffice}
Evaluate the two specified quaternion classes at a local point. Encode each invariant $0$ or $1/2$ by a bit. Away from $\mathfrak p$ both bits vanish. At the chosen place the possible pairs are
\[
 \begin{array}{c|l}
 k_{\mathfrak p}&(1,0),\ (0,1),\ (1,1)\\
 \text{any proper finite extension of }k_{\mathfrak p}&
 (0,0),\ (1,0),\ (0,1),\ (1,1).
 \end{array}
\]
A global point requires sum zero in both coordinates by reciprocity. The first row rules this out over $k$. Over a proper finite extension, if there is a single place above $\mathfrak p$, use the newly available zero. If there are three places, use the three distinct nonzero vectors. More generally, any number of places at least two can be grouped into pairs and triples. Equal vectors cancel in pairs.

For example, in a quadratic extension the place may split into two. Use $(1,0)$ at both places. If it stays inert or ramifies, use $(0,0)$ at the unique place. In both cases the two global sums vanish.

The construction also proves that the classes generate modulo constants and that rational points are dense in the Brauer--Manin set over finite extensions. This approximation step converts cancellation into existence. It uses simultaneous norm equations and the approximation theorem for Ch\^atelet surfaces \cite{CTSSD}.

\sub{Why even a smaller model needs three dimensions}
Write $Z=Z_{\mathfrak p}$. If a scheme $Y$ of dimension at most two presented $P_Z$, a $k(Z)$-point of $Y$ would have image with residue field $E\subseteq k(Z)$ of transcendence degree at most two. Since $Y(E)\ne\varnothing$, also $Z(E)\ne\varnothing$. This gives a rational self-map of $Z$ whose image has dimension at most two.

\key{By \bk{501}{Proposition 408.4}, every such self-map over $k$ acts invertibly on the geometric Brauer group, a two-dimensional $\mathbb F_2$-space. A resolution of a geometrically unirational image of dimension at most two has trivial geometric Brauer group. Hence $3\le d_{\rm all}(P_Z)\le5$.}

\foot{\textbf{Volumes III and II}\enspace See \bk{683}{Lemma 404.2}, \bk{684}{the approximation input}, \bk{693}{the global argument} and \bk{501}{Proposition 408.4}. Five is an upper bound. Minimizing with only the algebraic answers fixed is a separate problem.}

\head{levels}{How much can one observation record hide?}{12\quad EXACT DEPTHS AT A FIXED CUTOFF}
Fix an integer $a\ge1$. We test every extension of $\mathbb Q$ of transcendence degree less than $a$. One and the same record of answers can be compatible with every sufficiently large recovery depth.

\sub{The size of the ambiguity}
Call a predicate \emph{proper} if a proper scheme presents it. For such a $P$ let $\eta(P)$ denote recovery depth with competitors restricted to proper predicates below $P$. Put
\[
 m_0=
 \begin{cases}
  5 & a=1,\\
  a+2^{a+1}-1 & a\ge2 .
 \end{cases}
\]
Consider pairs $(I,\epsilon)$ with $I\subseteq\mathbb Z_{>0}$ finite and $\epsilon\in\{0,1\}$, ordered by inclusion and the usual bit order. For each nonempty finite antichain $S$ of pairs, \bk{502}{Theorem 408.5} gives a proper predicate $P_S$. All agree below $a$, fail over $\mathbb Q$ and succeed over every strictly larger algebraic extension. Moreover, $P_S\le P_T$ exactly when each pair in $S$ dominates some pair in $T$.

\key{The construction gives
\[
 \eta(P_S)=\gamma(P_S)=d_{\rm all}(P_S)
 =m_0+\max_{(I,\epsilon)\in S}(2|I|+\epsilon).
\]
For $a=2$ singleton antichains with $(|I|,\epsilon)=(0,0),(0,1),(1,0)$ give depths $9,10,11$ with identical answers even on all curve fields. The starting bound need not be optimal.}

\sub{Why the common answers leave the depths intact}
Each pair contributes a product of $m_0+\epsilon$ curves and $|I|$ surfaces. The fivefold and a second common alternative for $a\ge2$ supply the lower answers while missing every product's generic field. At that field another product has a point precisely when its pair is below the first. The antichain therefore isolates each term.

Replace one largest product by a proper competitor agreeing below its dimension but missing its generic field. This uses a quadratic form remaining anisotropic under every self-embedding, via odd degrees and Springer's theorem. The lost answer proves the lower bound for $\eta$. The original construction bounds $d_{\rm all}$ from above.

\foot{\textbf{Proof route}\enspace \bk{417}{Theorem 396.1}, \bk{424}{143.1}, \bk{1285}{406.4}, \bk{499}{408.1} and \bk{503}{the final replacement}. The general inequality is $\eta\le\gamma\le d_{\rm all}$.}

\head{logic}{When does an implication persist?}{13\quad COMPARISON OVER EXTENSIONS}
Over $\mathbb Q$, let $P$ assert that $2$ is a square and $Q$ that $3$ is a square. The implication holds vacuously at $\mathbb Q$ and fails at $\mathbb Q(\sqrt2)$. We can ask which choices of base field $K$ make it permanent. For any two finite-type predicates write
\[
 I(P,Q)(K)=1
 \quad\Longleftrightarrow\quad
 \text{for every }L/K,\quad P(L)=1\ \Longrightarrow\ Q(L)=1 .
\]
In the example it suffices to test $K(\sqrt2)$. Every extension satisfying $P$ contains a copy of this field. If $2$ is a nonsquare in $K$, expanding $(a+b\sqrt2)^2=3$ forces $ab=0$. We obtain a formula valid also when $2$ is already a square,
\[
 I(P,Q)(K)=1\quad\Longleftrightarrow\quad
 3\in K^{\times 2}\ \text{or}\ 6\in K^{\times 2}.
\]

\sub{What replaces the single test field?}
Take $P=P_X$ and $Q=P_Y$ in characteristic zero. Assume $I(P,Q)(K)=1$. Test the function field of each irreducible component of $(X_K)_{\mathrm{red}}$. A point of $Y$ there gives a morphism on a dense open. Shrink these opens to avoid the other components and repeat on the closed remainder. The hypothesis still applies to its generic points. Noetherian induction gives a finite partition into locally closed pieces mapping to $Y_K$. Conversely, every field-valued point lands in one piece, where the map supplies the required witness.

\sub{The cost of varying the base}
The pieces and their maps give finite data for each successful $K$. Can one finite system describe all successful fields at once? In the completed lattice $I(P,Q)$ is the union of all finite-type $D$ satisfying $D\wedge P\le Q$. A single finite-type description exists exactly when these witnesses have a greatest member.

\key{Even smooth projective inputs can fail this condition. \bk{868}{Theorem 114.5} supplies a curve and an eightfold over $\mathbb Q$ whose point predicates agree on all number fields, yet whose relative implication has no finite-type presentation.}

\foot{\textbf{Volume IV}\enspace \bk{863}{Theorem 114.1} gives the completed lattice interpretation. See \bk{864}{Theorem 114.2} for the geometric criterion and \bk{868}{Theorem 114.5} for the example using the section construction of Section 98.}

\head{decision}{Can one fixed field decide comparison?}{14\quad DECISION PROBLEMS}
A field that detects every failure in a family might seem to settle the comparison problem. This reasoning leaves a second problem open. Can one decide realizability over that field as the input structure varies?

\sub{Where the computation enters}
For this construction let $C/\mathbb Q$ now denote a smooth projective geometrically integral curve of genus four, and let $B$ be a conic. The pair is chosen in \bk{704}{Lemma 72.2}. Over every number field a point on $C$ forces a point on $B$. At the generic point of $C$ this implication fails. Put $F=\mathbb Q(C)$, so $B(F)=\varnothing$.

Fix a halting set complete among computably enumerable sets, denoted by $\mathcal H$. An arithmetic interpretation of the integers supplies schemes $W_e$ mapping to $C$ with $W_e(F)\ne\varnothing$ exactly when $e\in\mathcal H$. Compare
\[
                  X=B\sqcup C,\qquad Y_e=B\sqcup W_e .
\]
The map $Y_e\to X$ gives one implication. For the reverse, a point of $C$ over a characteristic-zero field has either closed or generic image. A closed image supplies a point of $B$ via its residue number field. A generic image embeds $F$, so a point of $W_e$ over $F$ suffices. If none exists, $F$ itself witnesses failure.

\sub{Transferring both predicates together}
A simultaneous construction gives simple rank-three matroids $M_e,N_e$. Their answers agree over every number field, every field of positive characteristic and every extension of every completion of $\mathbb Q$. Still,
\[
 e\in\mathcal H\quad\Longleftrightarrow\quad
 P_{M_e}\le P_{N_e}\quad\Longleftrightarrow\quad P_{N_e}(F)=1 .
\]
The reverse inequality always holds. Implication and equality are therefore both complete among computably enumerable problems, whether comparison ranges over all fields or over characteristic-zero fields. One can enumerate proofs of true comparisons from the field axioms. No algorithm decides every input. Restricting comparison to all finite fields gives a decidable problem by Ax's theorem \cite{Ax}.

\foot{\textbf{Volume IV}\enspace \bk{703}{Theorem 72.1} and \bk{704}{Lemma 72.2}. See \bk{706}{Proposition 72.4} for the arithmetic construction and \bk{707}{Lemma 72.5} for transfer with a common size cutoff. The fixed test field works for the constructed family.}

\head{recognition}{Do the small subfields fit together?}{15\quad GENERATION AND RECOGNITION}
Let $M/k$ be a finite Galois extension and let $E,F$ be intermediate fields. Suppose the subfields of $E$ of degree at most $D$ over $k$ generate $E$ inside $M$. If every one of them admits a $k$-embedding into $F$, must $E$ embed into $F$? The chosen embeddings need not extend to a single map on the compositum.

\sub{An example with seven planes}
Take $A=(\mathbb F_8,+)$ as a three-dimensional vector space over $\mathbb F_2$ and let the nonzero scalars act by multiplication. Use the group
\[
            G=A\rtimes\mathbb F_8^\times,\qquad |G|=56 .
\]
For a concrete Galois extension take $M=\mathbb Q(x_g\mid g\in G)$ with independent variables permuted by left translation and $k=M^G$. Choose a line $H$ and a plane $J$ in $A$. Set
\[
        E=M^H,\quad [E:k]=28,\qquad F=M^J,\quad [F:k]=14 .
\]
The scalar group has prime order seven, so any overgroup of $H$ with nontrivial projection maps onto it. Conjugation then carries $H$ through all seven lines, forcing the overgroup to be $G$. Inside $A$, two distinct planes through $H$ intersect in $H$. Their fixed fields, each of degree fourteen, generate $E$. Smaller degrees give only $k$ and $M^A$.

\sub{What an embedding test forgets}
All seven planes are conjugate. A nonidentity scalar generates the entire scalar group, so a plane it stabilized would contain every nonzero vector. Thus each plane field embeds in $F$, and $M^A$ already lies there. Every proper intermediate field of $E/k$ passes the embedding test. The whole field fails by degree.

\key{For this $E$ the least generating bound is fourteen. Recognition against all finite intermediate targets requires degree twenty-eight. Each small test is free to choose its own conjugate.}

\foot{\textbf{Volume V}\enspace The example illustrates the two definitions in \bk{1033}{Section 127.1}. For $E=M^H$ and $F=M^J$, a $k$-embedding of $E$ into $F$ exists precisely when $J$ lies in some conjugate of $H$.}

\head{galois}{Which Galois groups allow a uniform bound?}{16\quad PROFINITE RIGIDITY}
Now let $E$ range over \emph{all} finite intermediate fields in an algebraic Galois extension $M/k$. Write $\Gamma=\operatorname{Gal}(M/k)$. Let $b^*(\Gamma)$ be the least uniform degree bound for internal generation and $c^*(\Gamma)$ the corresponding recognition bound, allowing every finite intermediate target. The previous example separates the costs for a single field. The finiteness questions for the whole extension have the same answer.
\[
 \begin{aligned}
 b^*(\Gamma)<\infty
 &\ \Longleftrightarrow\ c^*(\Gamma)<\infty\\
 &\ \Longleftrightarrow\ \Gamma\text{ has an open normal abelian subgroup}\\[-2pt]
 &\hspace{80pt}\text{of finite exponent.}
 \end{aligned}
\]

\sub{Why both restrictions appear}
Recognition implies generation. Take the target to be the compositum of all the small subfields of $E$. An embedding of $E$ into that compositum forces equality by degree.

If generation works in degree $D$, each open subgroup is the intersection of its overgroups of index at most $D$. The corresponding coset actions separate elements, so every element has order dividing $\operatorname{lcm}(1,\ldots,D)$. This already excludes the additive group $\mathbb Z_p$.

Finite exponent alone leaves room for $\prod_{n\ge1}S_3$, of exponent six. Every open subgroup contains a nonabelian tail. The obstruction is quantitative. On the first $t$ factors the generating bound is at least $1+2^t$. The general proof uses such product bounds to obtain an open abelian subgroup.

\sub{The positive direction}
For $\prod_{n\ge1}\mathbb F_p$ under addition, every open subgroup is an intersection of hyperplanes of index $p$. Conjugation is trivial, so the same tests recognize embeddings. In the general theorem one must separate a subgroup from \emph{every} conjugate of another simultaneously. Characters of finite abelian quotients give a bound depending only on the index and exponent of the open normal abelian subgroup.

\foot{\textbf{Volume V}\enspace \bk{1034}{Theorem 127.1 and Lemma 127.2}, \bk{1035}{necessity} and \bk{1036}{Lemma 127.3}. The classification concerns bounded-degree subfield tests. A geometric realization of a prescribed predicate requires further arguments.}

\head{surface}{Can curve tests replace a surface test?}{17\quad AN OPEN PROBLEM}
Let $X$ be a projective K3 surface over a number field $K$. Assume geometric Picard rank one and index one. The index is the greatest common divisor of the degrees of closed points. Suppose $X(K)$ is not Zariski dense. Write
\[
 U=X\setminus\overline{X(K)},\qquad F=K(X).
\]
Removing the Zariski closure leaves a nonempty open without a $K$-point. If we kept even one rational point, its presence would give a positive answer over every extension.

\sub{Why the generic point matters}
Every $F$-point of $U$ gives a rational map from $X$ to $X$. A constant image is impossible since $K$ is algebraically closed in $F$. A curve image would give a dominant map to its smooth projective normalization. This curve has genus zero, since a nonzero regular differential would pull back to one on a resolution of $X$, whose irregularity is zero. Blowing up closed points to resolve the map preserves the index, since each exceptional line has a point over the residue field of its centre. A zero-cycle of degree one therefore pushes forward to one on this genus-zero curve, forcing it to split. Its dense rational points put the image inside the removed closure.

Thus every $F$-point is generic. If $U(E)\ne\varnothing$ and $e_E\le e_F$, the closure in $U$ of an $E$-point's image also has an $F$-point. It must equal $U$, giving $F\hookrightarrow E$. Hence $e_F$ is minimal of rank two. Every minimal type of rank two comes from the generic point by the residue field argument on \atp{dimension}.

\key{\textbf{\bk{1966}{Problem 409.1}.} Must $\gamma(P_U)=2$? Equivalently, is there one finite-type $K$-scheme $D$ with
\[
 D(F)=\varnothing,\qquad D(K(C))\ne\varnothing\quad\text{for every }C\text{ in }U?
\]
Here $C$ ranges over all geometrically integral locally closed $K$-curves. Choosing $D$ separately for each curve would leave the question open.}

To see the role of the algebraic fields in this formulation, take $V$ from \atp{conic} over $K$ with forbidden field $F$. If $D$ exists, $P_U\wedge(P_D\vee P_V)$ misses $F$. It retains every positive test of transcendence degree at most one. Either the field contains a proper algebraic extension of $K$, or a point has to come from a geometrically integral curve in $U$.

\foot{\textbf{The reduction}\enspace \bk{1966}{Problem 409.1}, \bk{1289}{Corollary 180.2 and its discussion} and \bk{484}{Corollary 171.4}. Here $d_{\rm all}=2$. Theorem 171.3 excludes $\gamma=0$, so the only alternative is $\gamma=1$.}

\head{tower}{What would a counterexample require?}{18\quad ONE LIMIT FIELD}
Keep $F=K(X)$ and $U$ from \atp{surface}. For $\gamma(P_U)=1$ the generic type must be approximated on every finite list of answers by the curve fields $K(C)$. The curve can change with the list. \bk{1287}{Theorem 180.1} collects these approximations into one field.

\key{\textbf{An equivalence.} Recovery drops to one exactly when there is a tower of $K$-embeddings
\[
 F\xrightarrow{\sigma_1}F\xrightarrow{\sigma_2}F\xrightarrow{\sigma_3}\cdots
 \qquad L=\varinjlim F
\]
whose limit satisfies every sentence $\forall x\,\exists y\,\psi(x,y)$ true in all the indicated curve fields. Here $x,y$ are finite tuples and $\psi$ is a quantifier-free ring formula over $K$.}

Every finite tuple in $L$ occurs at a finite stage, so $e_L=e_F$. The extra freedom concerns witnesses for a given tuple. A later copy can supply them after the tuple has been carried forward by the embeddings. The proof first handles finitely many such demands with a single embedding and then schedules all demands by countability.

\sub{A necessary test at every prime}
Put $\operatorname{vcd}_p(E)=\operatorname{cd}_p(E(\sqrt{-1}))$, using Galois cohomological dimension. \bk{1293}{Theorem 182.1} forces
\[
 \operatorname{vcd}_p(F)=4,\qquad \operatorname{vcd}_p(L)\le3
 \qquad\text{for every prime }p
\]
on the same limit. It remains open whether these cohomological bounds suffice for the common sentence condition.

Each prime must divide infinitely many step degrees $[F:\sigma_i(F)]$. Otherwise, start after the last such step and adjoin $\sqrt{-1}$ and the $p$th roots of unity to the constants. Regularity preserves the step degrees. A nonzero degree-four class modulo $p$ then survives. Indeed, restriction followed by corestriction multiplies it by a degree prime to $p$. Continuity carries the surviving class to the limit, contradicting the bound.

\foot{\textbf{Volume VI}\enspace \bk{1287}{Theorem 180.1}, \bk{1288}{construction of the embeddings}, \bk{1293}{Theorem 182.1} and \bk{1295}{Corollary 182.4}. The embeddings are pullbacks by dominant rational $K$-self-maps of $X$.}

\head{images}{How many images can one curve have?}{19\quad A FIXED NORMALIZATION}
Fix an ample line bundle $A$ on $X$ over $K$ and a smooth projective geometrically integral curve $C/K$. Write
\[
 N(R)=\#\{D\subset X:D\text{ an integral }K\text{-curve},\ D^\nu\simeq_K C,\ A\cdot D\le R\},
\]
where $D^\nu$ denotes normalization. \bk{1718}{Theorem 313.1} gives finiteness for every finite $R$. Counting parametrizations would change the question. On an elliptic curve with infinitely many rational points, translations can yield infinitely many parametrizations of one image.

\sub{What failure would force}
Suppose $\gamma(P_U)=1$. \bk{1723}{Theorem 315.3} produces a curve $C$ of positive genus and two dominant rational self-maps of $X$ over $K$. Starting from one image of $C$ meeting $U$, every finite word in these maps gives a distinct curve with this same normalization. Write $D_0$ for the initial degree and $b_i>1$ for the integers defined by $f_i^*A\equiv b_iA$. Put $M=\max(b_1,b_2)$ and choose $\sigma>0$ with $b_1^{-\sigma}+b_2^{-\sigma}=1$.

\key{For every $R\ge D_0$ the same curve satisfies
\[
 N(MR)-N(R)>(R/D_0)^\sigma .
\]
Thus sharp recovery would follow if for every positive-genus normalization $C$ of a curve meeting $U$ and each integer $M\ge2$ these interval counts were $R^{o(1)}$ or smaller along some unbounded sequence.}

\sub{Why even a single interval matters}
Stop each branch of the binary tree the first time the degree exceeds $R$. The internal vertices give distinct curves of degree at most $R$, so there are at most $N(R)$ of them. A step increases degree by at most its multiplier, so every leaf lies in $(R,MR]$. Give the root weight one. Split each weight in proportions $b_1^{-\sigma},b_2^{-\sigma}$. Every leaf has weight below $(D_0/R)^\sigma$. Their weights sum to one, proving the bound even if degrees sometimes decrease.

\foot{\textbf{Volume VII}\enspace \bk{1718}{Theorem 313.1}, \bk{1723}{Theorem 315.3}, \bk{1725}{Theorem 315.5} and \bk{1739}{Remark 318.4}. The sufficient sparsity condition remains open. The sequence may depend on both $C$ and $M$.}

\head{nodes}{Can counting nodes reveal a prime divisor?}{20\quad REDUCTION OF PAIRS}
A dominant rational $K$-self-map $f$ of $X$ has two multipliers. For a sufficiently positive very ample bundle $A$ over $K$ and a nonzero regular two-form $\omega$, write
\[
 f^*A\equiv b_f A,\qquad f^*\omega=\lambda_f\omega,\qquad
 \lambda_f\in\mathbb Z,\quad\deg f=\lambda_f^2 .
\]
The step degree on \atp{tower} is $\lambda_f^2$. How can one measure its prime factors on curves?

\sub{Choose one curve for a bounded range}
Fix an ordinary good place $v$ above the prime $r$ where $A$ extends as a relatively very ample bundle on a smooth projective model. For each integer $R\ge2$ and every sufficiently large prime $p$, \bk{1898}{Theorem 363.11} selects a smooth $C\in|pA|$ over $K$ with smooth reduction. For every $f$ with $b_f\le R$, the restriction normalizes its image, which is smooth or nodal.

Fix an extension of $v$ to $\overline K$. At each geometric node compare the two points of $C$ above it. Count two if they reduce to the same point and zero otherwise. Let $N_v$ be the sum, and put $q=r^{v_r(|\lambda_f|)}$. The theorem gives
\[
 N_v=(q-1)C^2+\alpha_v(f)p,\qquad
 0\le\alpha_v(f)\le(b_f^2-q)A^2.
\]
Since $C^2=p^2A^2$ and $p>R^2$ can be imposed, the correction is strictly smaller than $C^2$.

\key{Thus $q=1+\lfloor N_v/C^2\rfloor$. Even a positive count below $C^2$ gives $q=1$. If every count stayed below this threshold at one fixed place along unbounded cutoffs, the prime $r$ would divide no step degree. This would prove $\gamma(P_U)=2$.}

\sub{What the count distinguishes}
At $r=2$, for example, a count in $[C^2,2C^2)$ gives $q=2$. Thus $2$ divides $\lambda_f$ exactly once and $v_2(\deg f)=2$. A count in $[2C^2,3C^2)$ would give $q=3$, impossible at this place. Both statements concern the selected curves in the theorem.

\foot{\textbf{The remaining issue}\enspace \bk{1314}{Lemma 189.1}, \bk{1898}{Theorem 363.11} and \bk{1900}{the choice of curves}. The curve may change with $R$. Existence of a place giving the required exclusion is open.}

\head{frontier}{Three tests and one unresolved equality}{21\quad WHAT REMAINS TO BE DETERMINED}
Return to the seven planes on \atp{plane}. Suppose we know the three primes $2,3,5$ and know that the unknown predicate comes from a plane in $\mathbb F_2^3$. How many yes-or-no field tests identify it?

\sub{An exact answer with no adaptive choices}
Each plane is the kernel of a unique nonzero linear functional
\[
      u\longmapsto c_1u_1+c_2u_2+c_3u_3.
\]
Test the three fields obtained by adjoining $\sqrt2,\sqrt3,\sqrt5$, respectively. A positive answer in position $i$ means the $i$th basis vector lies in the plane, so $c_i=0$. A negative answer gives $c_i=1$. This reconstructs all three coefficients and hence every future answer.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\foreach \x/\a/\ans/\z in {-3.85/2/yes/0,0/3/no/1,3.85/5/yes/0}{
\node[fill=wash,minimum width=80pt,minimum height=23pt] at (\x,.48) {$\mathbb Q(\sqrt{\a})$};
\draw[->,thick,blue] (\x,.04)--(\x,-.6) node[midway,right,accent,font=\sffamily\small]{\ans};
\node at (\x,-.89) {$\z$};}
\end{tikzpicture}\par
{\smalltype\color{slate}The vector $(0,1,0)$ gives the plane $u_2=0$ and recovers $T_{2,5}$.}
\end{center}

Two binary tests, even chosen adaptively, have at most four possible transcripts. Three are therefore necessary. Yet all seven predicates have $\gamma=0$. Depth measures the transcendence degree of the fields needed to test for a loss. It does not count the queries needed to identify a member of a family.

\sub{Two problems beyond this finite calculation}
\textbf{Equality.} Does $\gamma(P)=d_{\rm all}(P)$ hold for every nonzero finite-type predicate over a number field? By \bk{488}{Corollary 171.8}, a strict inequality at intrinsic dimension $d>0$ would already occur on a smooth geometrically integral affine hypersurface of dimension $d+2$, preserving both invariants.

\textbf{Prescribed answers.} The family on \atp{levels} has a specially chosen common record. For any given $P$ of positive intrinsic dimension over a number field, \bk{414}{Corollary 395.2} preserves its full algebraic record at all sufficiently large depths. For $0<t<\gamma(P)$, can we always construct an ordered family strictly below $P$ at all sufficiently large depths, retaining every answer through $t$? See \bk{415}{Theorem 395.4} and \bk{418}{Theorem 396.2} for cases already settled.

\foot{\textbf{Open directions}\enspace See the \bk{1964}{research questions}, \bk{1966}{Section 409} and \bk{1992}{problem register}. The three-test calculation concerns only the indicated family of seven predicates.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The \href{\site}{edition page} links to the \bk{1}{collected book} of 2,071 pages and seven separately paginated volumes. The first column links to the contents of each volume. Result numbers open the relevant pages of the collected book. The last column returns to the discussion in this survey. Section numbers need not follow the reading order.

\begingroup\smalltab\renewcommand{\arraystretch}{1.47}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.35\linewidth}Yl@{}}
\toprule
\textbf{Vol.}&\textbf{Subject}&\textbf{Selected entry points}&\textbf{Survey}\\\midrule
\vol{01}{3}{I}&Realization spaces and arithmetic spectra&\bk{21}{2.2}, \bk{23}{3.4}, \bk{25}{4.1}, \bk{199}{44.1}&\pg{period}{5}--\pg{cost}{8}\\
\vol{02}{3}{II}&Field predicates, observation and dimension&\bk{353}{112.1}, \bk{365}{113.1}, \bk{370}{113.8}, \bk{483}{171.2}, \bk{502}{408.5}&\pg{conic}{4}, \pg{depth}{9}--\pg{levels}{13}\\
\vol{03}{3}{III}&Arithmetic models, points and extension degrees&\bk{514}{13.5}, \bk{683}{404.2}, \bk{690}{407.1}&\pg{fivefold}{12}, \pg{atlas}{23}\\
\vol{04}{3}{IV}&Definability and decision problems&\bk{703}{72.1}, \bk{863}{114.1}, \bk{864}{114.2}, \bk{868}{114.5}&\pg{logic}{14}--\pg{decision}{15}\\
\vol{05}{3}{V}&Galois recognition and bounded expression&\bk{1034}{127.1}, \bk{1034}{127.2}, \bk{1036}{127.3}&\pg{recognition}{16}--\pg{galois}{17}\\
\vol{06}{3}{VI}&Surfaces, cohomology and ramification&\bk{1287}{180.1}, \bk{1293}{182.1}, \bk{1295}{182.4}, \bk{1314}{189.1}&\pg{surface}{18}--\pg{tower}{19}, \pg{nodes}{21}\\
\vol{07}{3}{VII}&Maps, towers and elementary equivalence&\bk{1718}{313.1}, \bk{1723}{315.3}, \bk{1725}{315.5}, \bk{1898}{363.11}&\pg{images}{20}--\pg{nodes}{21}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Can we prescribe both spectra at once?}
For a finite Galois extension of $\mathbb Q$ with group $G$ fix a nonempty support $B\subseteq G$ stable under conjugation and positive powers. Form
\[
                   D(B)=\bigcup_{\substack{H\le G\\H\subseteq B}}
                                  [G:H]\mathbb Z_{>0}.
\]
The argument on \atp{density} shows why a number field degree must lie here. The subgroup fixing the field lies in the support after passing to a common Galois extension. Its image in $G$ has index dividing that degree.

\bk{514}{Theorem 13.5} gives a converse. A nonempty set $S$ of number field degrees occurs with support $B$ exactly when $S\subseteq D(B)$, $S$ is closed under multiples and $S$ is eventually periodic. Even a single rank-three matroid suffices. Prescribing the actual realizing fields, as on \atp{plane}, asks for different data.

\foot{\textbf{Navigation}\enspace The \ov{1}{overview} and \gd{2}{reading guide} complement the \bk{2002}{thirty core results}, \bk{2008}{concordance of fifteen studies} and \bk{2049}{proof notes}. If a viewer ignores the page in a link, search for the indicated result number.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{Three comparisons}
\textbf{Counting and existence.} Lang and Weil \cite{LW} estimate the number of points of an absolutely irreducible variety over a finite field. The argument on \atp{period} uses positivity on each sufficiently large field of definition. A second step identifies which piece a fixed point can occupy. The small fields matter again when prescribing the gaps of a spectrum.

\textbf{Dimension and approximation.} Daans, Dittmann and Fehm \cite{DDF} compare existential rank and essential dimension for diophantine sets. For a point predicate the two formulas on pp.~\pageref*{p-dimension}--\pageref*{p-recover} isolate a different issue. Realizing a minimal type requires all its answers in one field. Approximating it allows a different field for every finite list. The difference between the two quantifiers is exactly where the surface problem enters.

\textbf{Generation and recognition.} Checcoli \cite{Che} studies bounded local degrees and generation by elements of bounded degree in algebraic extensions. The recognition problem on \atp{recognition} lets each small field choose its own embedding into a target. The example of order 56 shows why this matters even in a finite extension.

The construction on \atp{fivefold} uses the arithmetic of Ch\^atelet surfaces \cite{CTSSD}. Cancelling local invariants gives compatible local data. To pass from those data to actual points requires the approximation step.

\sub{References}
\begingroup\fontsize{10.3}{12.65}\selectfont
\renewcommand{\section}[2]{}
\endgroup

\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted with the exposition, examples, proof sketches, literature checks and \LaTeX{} source. Python checks covered the seven planes and the finite-field example through degree 100. The survey reports selected results of \cite{Book}. These checks do not establish all proofs in the seven volumes.}
\label{lastpage}
\end{document}